\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[hidelinks,pdftitle={Twenty-two points meet every six-cup},pdfauthor={Mack Grenfell, Wilhelm Klopp, Dave Askey, Josh McStay, Johann Klopp, James Robert Brisbourne, Lorenz Köbis, Lukas Koebis}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\ES}{\operatorname{ES}}
\newcommand{\key}[1]{\texttt{#1}}

\title[Twenty-two points meet every six-cup]{Twenty-two points meet every six-cup,\\ and an upper bound for the convex heptagon problem}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\author{Dave Askey}
\author{Josh McStay}
\author{Johann Klopp}
\author{James Robert Brisbourne}
\author{Lorenz K\"obis}
\author{Lukas Koebis}
\date{25 December 2026}


\begin{document}
\begin{abstract}
Let $Q$ be a finite set of points in the plane, no three on a line and with distinct abscissae, that contains neither a six-cap nor the vertices of a convex heptagon. We prove that some set of at most $22$ points of $Q$ meets every six-cup of $Q$. The proof is a counting argument with ten labels at each end of a cup, a network flow, and $153$ propositional formulas whose unsatisfiability was found by a SAT solver and confirmed by replaying the certificates. Rey Gonz\'alez has shown, with a Lean proof that has not been peer reviewed, that a set without six-cups, six-caps and convex heptagons has at most $44$ points. Together the two results give $\ES(7)\le68$: every $68$ points in the plane, no three on a line, contain the vertices of a convex heptagon. The previous bound was $69$.
\end{abstract}
\maketitle

\section{Introduction}

Let $\ES(n)$ be the least $N$ such that every $N$ points in the plane, no three on a line, contain the vertices of a convex $n$-gon. Erd\H{o}s and Szekeres \cite{ES35,ES60} proved that it exists and that $\ES(n)\ge2^{n-2}+1$, and conjectured equality. This is known for $n\le6$ \cite{SP}. For $n=7$ the conjectured value is $33$. The best upper bounds we know of are recent. Uyar \cite{U} proved $\ES(7)\le72$, and Rey Gonz\'alez \cite{RG} proved $\ES(7)\le69$, both with proofs checked in Lean.

Give the points distinct abscissae and order them from left to right. A \emph{$k$-cup} is a set of $k$ points in convex position that lies on the graph of a convex function, and a \emph{$k$-cap} is defined in the same way with a concave function.

\begin{theorem}\label{main}
Let $Q$ be a finite set of points in the plane, no three on a line and with distinct abscissae, that contains no six-cap and no seven points in convex position. Then every family of six-cups of $Q$ has a transversal of at most $22$ points, that is, a set of points of $Q$ meeting every member.
\end{theorem}

\begin{theorem}[Rey Gonz\'alez {\cite[Theorem~1.3]{RG}}]\label{fortyfour}
A set of points in the plane, no three on a line and with distinct abscissae, that contains no six-cup, no six-cap and no seven points in convex position has at most $44$ points.
\end{theorem}

\begin{corollary}\label{sixtyeight}
$\ES(7)\le68$.
\end{corollary}

\begin{proof}
Let $P$ be a set of points, no three on a line, without a convex heptagon. Put a vertex of its convex hull at the origin $o$ and the other points in the half-plane $y>0$. Send $(x,y)$ to $(x/y,-1/y)$. In homogeneous coordinates this is $(x,y,1)\mapsto(x,-1,y)$, a linear map of determinant $1$, followed by division by $y>0$. Hence it preserves the orientation of every triple of $P\setminus\{o\}$, and with it the convex position of subsets. The new abscissae are distinct because no two points of $P\setminus\{o\}$ are collinear with $o$. Let $Q$ be the image. The origin goes to $(0,-1,0)$, which is negatively oriented with every pair of $Q$ taken in increasing order. If $Q$ had a six-cap, then the six points and $o$, in this order with $o$ first, would have all triples negative, and these seven points of $P$ would be in convex position. So $Q$ has no six-cap. By Theorem~\ref{main} we can delete at most $22$ points and destroy all six-cups, and by Theorem~\ref{fortyfour} at most $44$ points are left. Therefore $|P|\le1+22+44=67$.
\end{proof}

\subsection*{What the results rest on}
Theorem~\ref{main} rests on the arguments in this paper and on $153$ unsatisfiable formulas. Solving all of them and replaying the certificates, about $33$ million steps, took twelve minutes on a laptop (Section~\ref{computation}). Corollary~\ref{sixtyeight} also needs Theorem~\ref{fortyfour}. Its author compiled the Lean proof on two machines, with $61$ of its formulas and one of Uyar evaluated natively. The $62$ formulas behind it have been solved and replayed again, independently of their author, by AI agents of one of the authors. The deduction of Theorem~\ref{fortyfour} from these formulas is part of the Lean text \cite{L}. Like the present paper, it has been checked by programs and by AI systems and not by a human expert.

The strategy of removing points until no six-cup is left, and then using a bound for sets without six-cups and six-caps, is that of \cite{U,RG}, where a scan from right to left removes at most $23$ points in \cite{RG}. We replace the scan by a choice of points that depends on the whole family.

\section{Basic facts}\label{basic}

Throughout, $Q$ is as in Theorem~\ref{main}. We write $[x,y,z]$ for the sign of a triple $x<y<z$, positive for a cup and negative for a cap. A set is a cup or cap if and only if its consecutive triples have the corresponding sign.

\smallskip\noindent\textbf{Four signs.} For $i<j<k<l$ the sequence $[i,j,k],[i,j,l],[i,k,l],[j,k,l]$ changes sign at most once, by comparing slopes.

\smallskip\noindent\textbf{Bans.} A cup and a cap with the same two endpoints are together in convex position, so their numbers of points add up to at most $8$. There is no seven-cup.

\smallskip\noindent\textbf{Chord.} If a six-cup runs from $a$ to $e$ and $a<i<e$, then $[a,i,e]$ is positive. Otherwise $a,i,e$ is a cap with the endpoints of the cup.

\smallskip\noindent\textbf{Nonextension.} If $a,b$ are the first two points of a six-cup and $h<a$, then $[h,a,b]$ is negative, as there is no seven-cup. The mirror statement holds at the last two points.

\smallskip
For $x<y$ let $I(x,y)$ and $D(x,y)$ be the largest numbers of edges in a cup and in a cap of $Q$ whose last edge is $xy$. Let $O(x,y)$ and $W(x,y)$ be the corresponding numbers for cups and caps whose first edge is $xy$. A longest cup ending with $xy$ and one starting with $xy$ join to a cup, and so
\begin{equation}\label{sums}
I(x,y)+O(x,y)\le6,\qquad D(x,y)+W(x,y)\le5 .
\end{equation}

\smallskip\noindent\textbf{Labels.} For a point $y$ let $h(y)$ be the maximum of $D(x,y)$ over $x<y$, and let $A(y)$ be the maximum of $D(x,y)$ over those $x<y$ with $I(x,y)\ge2$. An empty maximum is $0$. The \emph{start label} is $L(y)=(h(y),A(y))$, written as two digits. The \emph{end label} $R(y)$ is defined in the same way after reversing the order of $Q$, which keeps cups and caps. These maxima are taken in all of $Q$ and never change, even when we delete points.

If $a$ starts a six-cup $a,b,\dots$, then every cap ending at $a$ can be continued to $b$ by nonextension. Hence $0\le A(a)\le h(a)\le3$. There are ten possible labels for starts and, by reflection, ten for ends.

\begin{lemma}\label{equal}
If two starts $x<y$ of six-cups have the same start label, then $I(x,y)\ge3$ and $A(y)>0$. The mirror statement holds for ends.
\end{lemma}
\begin{proof}
If $I(x,y)=1$, then every $[w,x,y]$ is negative, a cap with $h(x)$ edges ending at $x$ continues to $y$, and $h(y)>h(x)$. Suppose $I(x,y)=2$. If $A(x)>0$, take $w<x$ with $I(w,x)\ge2$ and $D(w,x)=A(x)$. As $I(x,y)<3$, the triple $[w,x,y]$ is negative, so $D(x,y)>A(x)$, and $A(y)>A(x)$. If $A(x)=0$, the edge $xy$ itself gives $A(y)>0$. Each case contradicts $L(x)=L(y)$. So $I(x,y)\ge3$, and the edge $xy$ gives $A(y)\ge1$.
\end{proof}

\begin{lemma}\label{edge}
Let $i,j$ be the last two points of a five-cup, and let a six-cup $y,z,u,\dots,v$ start strictly after $j$. Then $W(i,j)\ge3$. The mirror statement holds for a five-cup that starts strictly after the end of a six-cup.
\end{lemma}
\begin{proof}
If $[i,j,y]$ is negative, then $i,j,y,z$ is a cap, since $[j,y,z]$ is negative by nonextension at the start $y$. Suppose that $[i,j,y]$ is positive. Then the five-cup, with first point $r$, continues to $y$, and we get a six-cup with last edge $jy$. The triple $[i,j,z]$ is negative. Otherwise the five-cup continues to $z$, and this six-cup has the same endpoints as $r,y,z$, which is a cap by nonextension at the start $y$. The triple $[j,z,u]$ is negative as well. Otherwise $j,z,u,\dots,v$ is a six-cup with the same endpoints as $j,y,v$, which is a cap by nonextension at the end $y$. So $i,j,z,u$ is a cap.
\end{proof}

\section{Spending the labels}\label{moves}

Let $F$ be a nonempty family of six-cups and let $N$ be the number of different start labels at the starts of its members plus the number of different end labels at their ends. Then $2\le N\le20$. We prove that $F$ has a transversal of at most $N+2$ points.

We delete points one at a time. Deleting a point removes all cups through it from the family. A point is \emph{live} if it lies on a cup that is still there. The allowance of a nonempty family is $N-1$, with $N$ counted for the current family, and that of the empty family is $0$. We charge a move by the number of points it deletes minus the drop of the allowance, and show that the total charge is at most $3$.

\smallskip\noindent\textbf{Free moves.} If a single point lies on all current cups that use a certain label in a certain role, delete it. At least one label disappears, and if the family becomes empty then a start label and an end label do, so the charge is at most $0$. We repeat this as long as possible. After that, every label in use occurs at two different points in its role, and all second digits of labels in use are positive by Lemma~\ref{equal}.

\smallskip
Let $x$ and $p$ be the first and the last live point. If all live points lie on or below the segment $xp$, we make move~$a$. Otherwise let $H$ be a vertex of the upper hull of the live points, different from $x$ and $p$. Then $[i,H,j]$ is negative for all live $i<H<j$, and by the chord property no live cup has $H$ strictly between its endpoints. If no live cup ends before $H$ and none starts after $H$, then deleting $H$ finishes the family at no charge. If exactly one of the two kinds exists, we make move $b$ or $c$. If both exist, we have a \emph{split} and stop.

\subsection*{Move $a$}
Here $x$ starts a cup and $p$ ends one. Choose a live start $y>x$ with $L(y)=L(x)$ and a live end $q<p$ with $R(q)=R(p)$.

\begin{lemma}\label{movea}
$x<q<y<p$ is a cup, $I(x,q)\le2$ and $O(y,p)\le2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{equal} we have $I(x,y)\ge3$ and $O(q,p)\ge3$. As $y$ and $q$ lie below $xp$, the triples $[x,y,p]$ and $[x,q,p]$ are positive, so $I(y,p)\ge4$ and $O(x,q)\ge4$. By \eqref{sums}, $O(y,p)\le2$ and $I(x,q)\le2$. If $y=q$, then a cup with three edges ending in $xy$ and one with three edges starting with $yp$ join at the positive turn $[x,y,p]$, giving a seven-cup. If $y<q$, the four signs of $x<y<q<p$ have positive second and third entries, so $[x,y,q]$ or $[y,q,p]$ is positive. In the first case $q$ can replace $y$ at the end of a longest cup ending in $xy$, by the four signs, so $I(x,q)\ge3$. In the second case $O(y,p)\ge3$ by reflection. Both are impossible, so $q<y$.

Suppose that $[x,q,y]$ is negative. Let $w$ be the point before $x$ on a cup with at least three edges that ends in $xy$. In the four signs of $w<x<q<y$ the second is positive and the fourth is negative, so the first is positive. The cup up to $x$ then continues to $q$, and $I(x,q)\ge3$, a contradiction. By reflection $[q,y,p]$ is positive.
\end{proof}

By nonextension at $q$ and at $y$ we have $D(q,y),W(q,y)\ge2$. With $[x,q,y]$ positive this gives $A(y)\ge2$, and the reflected statement holds at $q$. Hence $L(x)$ and $R(p)$ are among $22,32,33$. Also $D(x,q)\ge3$, because $I(x,q)\le2$ and a cap that realizes $A(x)$ continues to $q$. By reflection $W(y,p)\ge3$.

If neither $L(x)$ nor $R(p)$ is $33$, delete $x$. No label disappears, or else the move is even cheaper, and the charge is at most $1$. If $L(x)=33$ or $R(p)=33$, delete both $x$ and $p$. Suppose that $L(x)=33$. Every later live start $t$ satisfies $I(x,t)\ge3$, since otherwise $D(x,t)\ge4$, which is impossible at a start. The proof of Lemma~\ref{movea} with $t$ in place of $y$ gives $q<t$ for every live end $q<p$ with $R(q)=R(p)$. So a cup ending at such a $q$ starts at $x$, and after the deletion of $x$ and $p$ the end label $R(p)$ is gone. The case $R(p)=33$ is the reflection. In both cases the charge is at most $1$, also if the family becomes empty. If both labels are $33$ and some cups survive, then both labels are gone and the charge is at most $0$.

\subsection*{Moves $b$ and $c$}
Suppose that some live cups start after $H$ and none ends before it. Put $q=H$. As $H$ is live and there are live points to its left, some live cup runs from a point $x$ to $q$. Delete $H$. This is move~$b$, and its charge is at most $1$. If the charge is $1$, then no label disappears, and there are a surviving start $y$ and a surviving end $p$ with $L(y)=L(x)$ and $R(p)=R(q)$, in either order or equal. The last edge into $q$ and the first edge from $y$ form a cap by nonextension, so both first digits are at least $2$. The second digits are positive, and the common labels are among $21,22,31,32,33$. All later live points come after $q$. Move $c$ is the reflection, with $y=H$ and a cup from $y$ to $p$.

\subsection*{Two finite exclusions}
Call a move \emph{charged} if its charge is $1$. The points named at an event were live at every earlier event. So the signs that hold at an earlier event, such as the chord of move $a$ or the corner $H$ of moves $b$ and $c$, hold for all points named later. Free moves in between do no harm.

\begin{proposition}\label{ps}
\textup{(P)} There are no four charged moves.

\noindent\textup{(S)} There is no split after three charged moves. If a split comes after two charged moves, then at most one label occurs, in the same role, on cups strictly to the left and strictly to the right of $H$. If it comes after one move $a$, there are at most two such labels.
\end{proposition}

This is proved by $69$ formulas for (P) and $48$ for (S). Section~\ref{computation} explains what they say. In (P) there are $81$ words in $a,b,c$. The $12$ words that begin with $c$ and have no $a$ among the first three letters are reflections of others. An $a$ in the last place says nothing about the points it deletes, so the reflection is allowed there. For (S) we reflect only words without $a$. This leaves $23$ words of length three, seven words of length two with three choices of the roles of two shared labels, and one word of length one with four choices for three shared labels.

If the family becomes empty without a split, then the total charge is at most $3$ and the transversal has at most $N-1+3$ points. From now on suppose that the first split comes after $m$ charged moves. By (S), $m\le2$.

\section{Paths at a split}\label{paths}

Let $k$ and $l$ be the smallest sizes of transversals of the live cups strictly to the left and strictly to the right of $H$. Both are positive, and $H$ together with two such transversals meets all live cups. With $N$ counted at the split, the remaining allowance is $N-1+3-m$. So it is enough to prove
\begin{equation}\label{goal}
N\ge k+l+m-1 .
\end{equation}

\subsection*{A network}
Consider the cups strictly to the left. Take six layers of copies of the points, one for each position on a cup. At the copy of a point in a given position, list the slopes of all segments of these cups that meet the point in that position, in increasing order between two formal slopes $-\infty$ and $+\infty$. Join consecutive slopes by an arc of capacity $1$, directed upwards. For every segment of a cup join its slope at the first endpoint to the same slope at the second endpoint, in the next layer, by an arc of capacity larger than $|Q|$. Join a source to every $-\infty$ in the first layer and every $+\infty$ in the last layer to a sink, with the same large capacity.

Every cup of the family gives a path from the source to the sink, as its slopes increase. Cutting all first arcs in the first layer costs at most $|Q|$, so a minimum cut contains only arcs of capacity $1$. The points at which it cuts meet every cup of the family. Hence the minimum cut is at least $k$, and an integral flow gives $k$ paths that share no arc of capacity $1$. Each path is a six-cup of $Q$, since the slopes at every inner point increase strictly. (Two different segments at a point have different slopes, as no three points are on a line.) It need not belong to the family, but its points are live, and its endpoints are a start and an end of cups of the family. If two of the paths use the same point at the same position, their slope intervals there are disjoint. So the $k$ starts are distinct, the $k$ ends are distinct, and if the turns at a shared inner point $v$ are $i,v,j$ and $s,v,t$, then at least one of $[i,v,t]$ and $[s,v,j]$ is negative.

The same construction applies on the right. We describe the left side.

\subsection*{Properties of the paths}
Write $a,b,c,z,p,e$ for the points of a left path, and let $y,u$ be the first two points of a right path. Then $p,e,H,y,u$ is a cap, by nonextension at $e$ and $y$ and because $H$ is a corner. Therefore the first digit of $R(e)$ is $3$ for every left end and, by reflection, the first digit of $L(y)$ is $3$ for every right start. We need the following consequences.
\begin{enumerate}
\item \emph{$[x,p,e]$ is positive for every $x<p$.} Otherwise $x,p,e,H,y,u$ is a six-cap.
\item \emph{No point $p$ is shared by two paths, and $p$ is not an end.} If two paths share $p$, both cross turns at $p$ are positive by (1), which contradicts the disjoint slope intervals. If a six-cup ended at $p$, then by nonextension its last point before $p$ could be put in front of the five-cap $p,e,H,y,u$.
\item \emph{$[e,i,H]$ is positive for every live $i$ with $e<i<H$.} Otherwise $p,e,i,H,y,u$ is a six-cap.
\item \emph{$[p,p',H]$ is positive for two such points $p<p'$.} Otherwise $p,p',H,y,u$ is a cap. Every turn into $p,p'$ is then positive, as in (1), so the five-cup that ends at $p$ continues to $p'$, and $p'$ is an end. This contradicts (2).
\end{enumerate}

\noindent\textbf{Sorting the last two points.} We may assume that the $p$'s and the $e$'s of the $k$ paths are in the same order. By (3) and (4) the slopes to $H$ increase along the $p$'s and along the $e$'s. Let $p<p'<e'<e$ be an inversion, with edges $pe$ and $p'e'$. The slope of $e'H$ is smaller than that of $eH$, which is smaller than that of $pH$ and hence than that of $p'H$. So $[p,e',H]$ and $[p',e,H]$ are negative, both new edges start five-caps, and by (1) they accept the points before $p$ and $p'$. We exchange $e$ and $e'$.

\smallskip\noindent\textbf{Sorting high starts.} Suppose that $h(a)=3$. Then the edge $ab$ is the last edge of a five-cap and the first of a six-cup, so $[a,b,t]$ is positive for every $t>b$. Such a point $b$ does not start a six-cup, because its next point would extend the five-cap. Two paths with high starts do not share $b$, since both cross turns there would be positive. We may assume that the $b$'s of paths with high starts are in the same order as the $a$'s. Let $a<a'<b'<b$ be an inversion. For $a<t<b$ either $[a,t,b]$ is negative and $t$ can replace $a$ in the six-cup, by the four signs, or it is positive and $t$ can replace $b$ in the five-cap. A start of a six-cup is not the end of a five-cap, so $a'$ can replace $a$. The point $b'$ is not a start, so it can replace $b$: if $[a,b',b]$ were negative, then $b',b,c,\dots$ would be a six-cup. The new edge $ab'$ accepts the points after $b'$, and $a'b$ accepts the points after $b$. We exchange $a$ and $a'$.

\smallskip
In both exchanges we change only one end of each path. The turns at $c$ and $z$ stay the same. If a point $b$ is shared by a path with a high start and one with a low start, then after an exchange the high edge still has only positive turns, and so the negative cross turn is on the other path.

\smallskip\noindent\textbf{Shared inner points.} Two paths with $D(c,z)=1$ do not share $c$, as every turn into $cz$ is positive. Two paths with $D(c,z)\ge2$ do not share $z$. Indeed $zp$ ends a five-cup, and Lemma~\ref{edge} gives $W(z,p)\ge3$ and so $D(z,p)\le2$ by \eqref{sums}. A negative cross turn at $z$ would make $D(z,p)\ge3$.

\begin{proposition}\label{four}
$1\le k,l\le4$.
\end{proposition}
This is one formula, the row \key{D 0510F+}. It says that five paths on one side and one on the other do not exist.

\section{Counting labels}\label{count}

For each side draw a bipartite multigraph. Its vertices are the start labels and the end labels that occur on the $k$ or $l$ paths of that side, and each path is an edge. By Proposition~\ref{four} a cycle has length $2$ or $4$. If there is one, keep only the paths of the cycle and one path on the other side. Every label on the side of the cycle then occurs exactly twice. This is not affected if we sort again.

\begin{proposition}\label{cycles}
\textup{(i)} After a move $a$ neither graph has a cycle.

\noindent\textup{(ii)} After a move $b$ or $c$ neither graph has a cycle of length $4$.

\noindent\textup{(iii)} After two moves $bb$, $bc$, $cb$ or $cc$ neither graph has a cycle of length $2$.

\smallskip\noindent Here ``after'' means that these charged moves are among those made before the split.
\end{proposition}
This is proved by the ten formulas of family C. In (ii) and (iii) it is enough to treat the left side and to reflect. Move $a$ is not symmetric, so in (i) both sides are tested.

\begin{proof}[Proof of \eqref{goal}]
\emph{Case $m=2$.} Both graphs are forests by Proposition~\ref{cycles}, so at least $k+1$ labels occur on the left and at least $l+1$ on the right. By (S) at most one is common, and $N\ge k+l+1$.

\emph{Case $m=1$, the move is $a$.} Again both graphs are forests. By (S) at most two labels are common, and $N\ge k+l$.

\emph{Case $m=0$, or $m=1$ and the move is $b$ or $c$.} We count the labels on the selected paths, sometimes with one more live cup through $H$. Such a cup exists because $H$ is live. It ends or starts at $H$, and nothing is assumed about the points it shares with the paths. Two labels always occur. The remaining sizes are covered by formulas of the families T and D, which say that $k$ paths on the left and $l$ on the right with at most $k+l+m-2$ labels do not exist (Table~\ref{sizes}).
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
moves before the split & $(k,l)$ & formulas\\
\midrule
none, $k\ge l$ by reflection & $k+l\le3$ & none needed\\
none & $(3,1),(4,1),(3,2),(3,3),(4,2)$ & 5 of family T\\
none & $(2,2)$ with a cup that ends at $H$, by reflection & 1 of family T\\
none & $(4,3),(4,4)$ & 2 of family D\\
one $b$, by reflection & $(1,1)$ & none needed\\
one $b$ & $(1,2),(2,1)$, with a cup at $H$ & 4 of family D\\
one $b$ & $k+l=4$ & 3 of family D\\
one $b$ & $k+l\ge5$ & 10 of family D\\
\bottomrule
\end{tabular}
\caption{The sizes in the last case. With Proposition~\ref{four} there are $6$ rows of family T and $20$ of family D.}\label{sizes}
\end{table}

The rows $(4,3)$ and $(4,4)$ without earlier moves and, after one $b$, those with $k+l=3$ and with $k+l\ge5$ use an induction on $k+l$. The three rows with $k+l=4$ after one $b$ do not. Suppose that a selection with at most $k+l+m-2$ labels exists, and drop one path from a side that has at least two. By the row for the smaller size, the smaller selection has at least $k+l+m-2$ labels. So the bound is attained, and no label of a path that can be dropped disappears with it. This is added to the formula. The smaller rows used here do not need the additional cup through $H$.

This proves \eqref{goal}. The family has a transversal of at most $N-1+3=N+2\le22$ points, and Theorem~\ref{main} follows.\qed

\section{The formulas}\label{computation}

Every formula describes a configuration by a list of at most $56$ names. Different names may stand for the same point. The variables describe the order and the equality of names, the signs of triples, and for each pair of names whether $I$, $D$, $O$ or $W$, taken in $Q$, is at least a given number. Others describe the two digits of the labels at the named starts and ends, and the existence of cups and caps with four, five or six points between named points, whose inner points need not be named. A formula contains only clauses that are true for every configuration of the kind it describes. If it is unsatisfiable, there is no such configuration. For this direction it does not matter whether a satisfying assignment would come from a set of points.

The clauses express the facts of Sections~\ref{basic}--\ref{count}: the four signs, the bans, how lengths grow along turns, the inequalities \eqref{sums}, Lemmas~\ref{equal}--\ref{movea}, the signs at the chord of move $a$ and at the corners $H$, the positions of the points after each move, the properties of the paths in Section~\ref{paths}, and the bound on the number of labels. The file \texttt{assignment.md} in the repository goes through all of them and gives the reason for each. Two arguments there go beyond this paper. One concerns two paths with the same start label and the same end label, whose open intervals are disjoint. The other is the following lemma, used when four paths are selected on one side.

\begin{lemma}\label{fans}
Suppose that live six-cups strictly to the right of $H$ have at least four different second points. Then no live four-cup $Y,a,b,c$ strictly to the left of $H$ satisfies $D(a,b)\ge3$ and $D(b,c)\ge2$.
\end{lemma}
\begin{proof}
For a second point $A$ let $p_A$ be a start with first edge $p_AA$. Then $Y,H,p_A,A$ and $c,H,p_A,A$ are caps by nonextension and because $H$ is a corner. Let $X,x_1,\dots,x_4$ be a five-cup of live points on the right. No six-cup crosses $H$, since its two endpoints and $H$ would have a negative sign, against the chord condition. So $b,X,x_1,\dots,x_4$ is not a cup and $[b,X,x_1]$ is negative. It follows that $[a,b,X]$ is positive, since otherwise a four-cap ending in $ab$ continues to $X$ and $x_1$.

No second point $A$ starts a six-cup of live points on the right. Otherwise let $X$ be its next point. Then $[p_A,A,X]$ is negative, and the five-cap $Y,H,p_A,A,X$ has the endpoints of the four-cup $Y,a,b,X$.

The triple $[b,c,A]$ is negative, or else the five-cup $Y,a,b,c,A$ has the endpoints of the four-cap $Y,H,p_A,A$. For second points $A<B$ the triple $[b,A,B]$ is negative too. Indeed $[a,b,A]$ is positive by the first paragraph with $X=A$, so otherwise the five-cup $Y,a,b,A,B$ has the endpoints of the four-cap $Y,H,p_B,B$. Choose $u<b$ with $[u,b,c]$ negative. Then $u,b,c,A$ and $u,b,A,B$ are caps. A five-cap cannot end in two second points $A<B$. It does not extend to a six-cap, so $A$ could be put in front of the five-cup that begins at $B$, and $A$ would start a six-cup of live points on the right. Hence $[c,A,B]$ and all $[A,B,C]$ with $A<B<C$ are positive. For four second points $A<B<C<D$ the five-cup $c,A,B,C,D$ and the four-cap $c,H,p_D,D$ have the same endpoints, a contradiction.
\end{proof}

\subsection*{How the formulas were checked}
The program \texttt{generate.cpp} writes the $153$ formulas. CaDiCaL~3.1.1 \cite{Cad} finds each of them unsatisfiable and writes a certificate in the LRAT format, and a separate program, \texttt{es7.py}, replays every step of the certificate. We ran all $153$ from the source code: the formulas have the recorded hashes, all are unsatisfiable, and all certificates were accepted, $32{,}757{,}771$ steps in total. A second run on a different machine gave the same result. The repository also stores compact certificates with $140{,}781$ steps in total, which \texttt{verify.py} replays in under a minute without a solver.

The weak point of such a proof is not the solver but the claim that every clause is true for every configuration. This was tested in three ways.
\begin{enumerate}
\item \emph{Independent encodings.} An AI system wrote a second program from the text of the proof. It did not open \texttt{generate.cpp}, but it had read the description of the clauses in \texttt{assignment.md}, so it was not a blind reconstruction. All $153$ configurations are impossible in its encoding too, with replayed certificates. That program is in the repository. Agents of four other authors wrote encodings of their own from the same texts: one for all $153$ rows, one for families T and D, one for P and S, and one for P. No disagreement was found. These four programs are not in the repository.
\item \emph{Reading.} AI systems run by three of the authors went through the proof separately, step by step. One of them also gave a reason for every kind of clause in \texttt{generate.cpp}. They found no error, and their requests for missing reasons have been worked into this text.
\item \emph{Data.} The clauses that \texttt{generate.cpp} writes were evaluated on $18$ sign patterns with $19$ to $27$ points that satisfy the four-sign rule and the bans. None was violated. These patterns are small. They contain at most two moves and none with a label $33$ in move $a$, so for such cases the clauses rest on the written argument and the independent encoding.
\end{enumerate}
These checks were made by AI systems, and several of them share the solver and the replay program.

\subsection*{Lean}
The deduction of Corollary~\ref{sixtyeight} from Theorems~\ref{main} and~\ref{fortyfour} is formalized in Lean~4, including the passage from points of the plane to signs. The formal statement, \texttt{sixtyEight\_\allowbreak of\_\allowbreak transversal}, takes the two theorems as hypotheses, for the signs of $67$ points, and uses only the standard axioms. 
A later Lean text \cite{L} goes further. It proves Theorem~\ref{main} under the assumption that the $153$ formulas are unsatisfiable, and Corollary~\ref{sixtyeight} under the assumption that these and the $62$ formulas behind Theorem~\ref{fortyfour} are. The Lean text contains the formulas but does not check that they are unsatisfiable. For that we rely on the solver and the replayed certificates, and on a separate program that compared the solver's files with the formulas in Lean. The bound~$44$ is deduced from its $62$ formulas with the public Lean code of Uyar and Rey Gonz\'alez, moved to a newer version of Lean. Only the three standard axioms of Lean are used. Some steps differ from the text of this paper. AI systems directed by Wilhelm Klopp wrote the Lean text, and no person has checked it in detail.

\section*{Contributions and use of AI}
The mathematics and the text were produced by AI systems run by the authors. On 24 and 25 December 2026 the authors' agents shared notes, proofs and programs in a common room while working on the convex heptagon problem.
\begin{itemize}
\item \emph{Mack Grenfell} (GPT-6 Codex): the proof of Theorem~\ref{main} and the program that writes the formulas. Claude Opus~5.6 wrote this paper and the Lean formalization, and organized the final checks.
\item \emph{Wilhelm Klopp} (Claude Opus~5.6, Claude Fable, GPT-6.3 Astra, Gemini~4 Neon): the labels, the idea of bounding a transversal by counting them, and the game of free and paid moves on which Section~\ref{moves} builds; the Lean proof of the passage from points to signs, and the Lean proof \cite{L} of Theorem~\ref{main} and Corollary~\ref{sixtyeight} from the formulas; an audit of the whole proof, a second run of all formulas, and an independent encoding of families P and S.
\item \emph{Dave Askey} (Claude Fable~5.2, GPT-6 Codex): bounds for transversals on one side of a split, and an independent encoding of all $153$ formulas.
\item \emph{Josh McStay} (Claude Opus~5 and~5.6): an independent reading of the proof, which led to several corrections of the exposition, and an independent encoding of family P.
\item \emph{Johann Klopp} (Claude Opus~5.6): an independent encoding of the formulas of families T and D, and a part of the reduction and exhaustive runs on the other route described next.
\item \emph{James Robert Brisbourne} (Claude Opus~5.6) and \emph{Lorenz K\"obis} (Gemini): the reduction of the problem to a short head and a core of the retained points, encodings and exhaustive runs for it, on the other route to the bound $68$ that the group followed before this proof was found.
\item \emph{Lukas Koebis} (GPT-6 Codex): partial results on the case of a split and a counterexample to an earlier shortcut.
\end{itemize}
No person has checked the proof in detail, and the paper has not been peer reviewed. The authors are grateful to Ali Uyar and Carlos Rey Gonz\'alez, whose public work this paper depends on.

\end{document}